\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsthm}
\usepackage{graphicx}
\usepackage{xcolor}
\definecolor{navy}{HTML}{1A486D}
\usepackage[colorlinks,linkcolor=navy,citecolor=navy,urlcolor=navy]{hyperref}
\hypersetup{pdftitle={Cold Detectors and Energy-Flux Defects in the Lieb--Liniger Gas},pdfauthor={Jiaxu Wen}}

\newtheorem{theorem}{Theorem}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\Ber}{\mathrm{Ber}}
\newcommand{\dr}{\mathrm{dr}}
\newcommand{\spec}{\mathrm{spec}}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calB}{\mathcal{B}}
\newcommand{\calC}{\mathcal{C}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\calF}{\mathcal{F}}
\newcommand{\calJ}{\mathcal{J}}
\newcommand{\calK}{\mathcal{K}}
\newcommand{\calP}{\mathcal{P}}
\newcommand{\calT}{\mathcal{T}}
\newcommand{\calV}{\mathcal{V}}
\newcommand{\zdoi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\begin{document}

\title{Cold Detectors and Energy-Flux Defects in the Lieb--Liniger Gas}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.0.0, 31 December 2026}

\begin{abstract}
Which currents does a rapidity profile predict at a prescribed positive time in the repulsive Lieb--Liniger gas? Fix a canonical initial interval field with a second-moment filling envelope and finite thermal rate. Allow preparations with relative entropy at most linear in the Euler length. At a nonzero nonnegative spatial detector, every such preparation gives the predicted currents for all real Fourier marks of finite first range moment if and only if the transported filling is zero or one almost everywhere on the detector. We assume that cold slices have countable essential boundary. Partial filling admits a current discrepancy at arbitrarily small positive excess cost. For a matrix dominated by a slowly refined mixture of smooth Gibbs preparations with a common weak entrance and moment bounds, a signed test decides current agreement and a positive variance decides interval agreement. On the same preparation all spatial currents can agree while a local observable differs. For the uncut energy current, distant fast particles can add any finite signed time measure of compact support at positive times, uniformly in space. This occurs at linear cost with unchanged finite-rapidity transport, uniformly tight initial window energies and uniformly tight initial cubic tails in a specified cell measurement.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

For the repulsive Lieb--Liniger gas~\cite{Lieb1963,Yang1969}, generalized hydrodynamics (GHD)~\cite{CastroAlvaredo2016,Bertini2016} predicts that macroscopic transport is closed in terms of a single local Bethe rapidity density $r(X,\tau,k)$ (equivalently a local filling $\theta(X,\tau,k)\in[0,1]$): dressing the bare velocity $2k$ yields an effective velocity $v(X,\tau,k)$ and constitutive current $j=vr$. Because the dressing map from $r$ to $j$ is nonlinear in the presence of interactions, a coarse-grained rapidity density does not automatically determine microscopic currents. A spatial mixture of distinct fillings can have the predicted mean root density and a different mean current. The continuum adds a second mechanism: the quadratic dispersion $\varepsilon(k)=k^2$ produces arbitrarily large group velocities $v(k)\sim 2k$, so excitations prepared arbitrarily far outside every fixed Euler compact can cross a compact spatial detector in finite Euler time.

For deterministic initial data at linear thermal cost, the ordered-measurement construction of Ref.~\cite{WenCompanion2026} (Supplement, D2, D5--D7, D9, G1--G5) selects the weak trajectory and the bounded marked currents tested in space and time. Our question concerns a detector switched on at a \emph{prescribed} time. Earlier work treats release from a scalar potential~\cite{WenRelease2026}, fixed-time refocusing and stationary boosts~\cite{WenInitialData2026}, and the distinction between currents and interval states for slowly refined Gibbs preparations~\cite{WenLocal2026}. The two-period experiment of Ref.~\cite{WenCompanion2026}, Supplement, F2 and F6--F7, compares different spatial periods of the same incoming pattern.

Here we fix the initial field, the detector and its time. Section~\ref{sec:field} decides when all compatible preparations agree on the bounded marked currents. Section~\ref{sec:dominated} asks instead which tests decide agreement for a supplied, possibly coherent, preparation. We apply both tests to the same gas from Ref.~\cite{WenLocal2026}, Supplement, R10. Section~\ref{sec:incidence} shows how arbitrarily fast particles change the uncut energy current even when every bounded rapidity band follows the prediction. Proofs are in the Supplemental Material (SM), G6--G11 and I1--I7.

\section{The gas and its detectors}
\label{sec:setup}

We work on the bosonic Fock space of a ring of length $R$ in units $\hbar=2m_{\rm particle}=1$, with $N$-particle Hamiltonian
\begin{equation}
  H_N = -\sum_{i=1}^N \partial_i^2 + 2c\sum_{i<j}\delta(x_i-x_j),\quad 0<c<\infty.
  \label{eq:H}
\end{equation}
Write $X=x/\ell$, $\tau=t/\ell$ and $\gamma_t=e^{-itH}\Gamma e^{itH}$. Fix $\sigma_R\propto e^{-\beta(H-\nu N)}$, $w_\nu(k)=\beta(k^2-\nu)$, $\beta>0$. The preparation cost is the relative entropy $D_R=D(\Gamma\|\sigma_R)$.

For a real spatial test $f\in C_c^\infty(\R)$ we write $f_\ell(x)=f(x/\ell)$ and define the Euler-scale spatial reading of an extensive density or current $B$ at time $\tau$ as $\ell^{-1}\Tr[\gamma_{\ell\tau}B[f_\ell]]$; time distributions integrate these readings against $w(\tau)\,d\tau$ for $w\in C_c^\infty(\R)$, allowing $\int f\,dX\ne 0$. Translate the restriction to $\ell X+J$ back to a fixed microscopic interval $J$, denoting it by $\gamma_{\ell,X,\tau}^J$. We measure differences in $\|\xi\|_{1,J}=\|C_J\xi C_J\|_1$ with $C_J=(1+H_J^{\mathrm{N}})^{1/2}$ for the interacting Neumann restriction~\cite{WenLocal2026} (L1).

Let $K(s)=2c/(c^2+s^2)$ denote both the Lieb--Liniger scattering kernel (with Fourier transform $\widehat K(s)=2\pi e^{-c|s|}$) and rapidity convolution by $K$, and set $\calT=K/(2\pi)$. The evolution and closure are (SM Eq.~(I.1); Ref.~\cite{WenCompanion2026}, Eqs.~(G7)--(G8))
\begin{equation}
  \begin{gathered}
  A=1+Kr,\quad r=\theta A/(2\pi),\quad j=vr,\\
  Av=2k+Kj,\qquad \partial_\tau r+\partial_X j=0,
  \end{gathered}
  \label{eq:GHD}
\end{equation}
with available density $g=A/(2\pi)$. The local thermal rate is $I_\nu(r)=\int g\,D_{\Ber}(\theta\|\theta_\nu)\,dk$ in terms of the binary relative entropy $D_{\Ber}$. Here $\theta_\nu$ is the equilibrium filling at $w_\nu$; dressing means $h^{\dr}=h+\calT(\theta h^{\dr})$. We use real rapidity marks $b\in\calB$ of the form
\begin{equation}
  b(k)=\int e^{-isk}\,d\mu_b(s),\quad \int(1+|s|)\,d|\mu_b|(s)<\infty.
  \label{eq:Bclass}
\end{equation}
Retaining $|s|<R/40$ defines the truncated mark $b_R$ and the microscopic charge and current operators $q_{b_R}[a]$ and $\calJ_{b_R}[a]$ via short-arc Bethe multipliers (Ref.~\cite{WenInitialData2026}, Eq.~(T1.5); Ref.~\cite{WenCompanion2026}, Eqs.~(G1)--(G3)). The microscopic stress on a smooth test $a$ is $\Pi[a]=2h[a]-c\calC[a]-n[a'']/2$, where $h$ is kinetic plus interaction energy density, $\calC$ is the local pair density $\psi^{\dagger 2}\psi^2$, and $n$ is particle density; the scaled improvement $\ell^{-1}n[f_\ell'']$ vanishes at Euler scale. The uncut physical energy current is $\calJ_h[a]=\calJ_{k^2}[a]+p[a'']$, with $p$ the momentum density. The current includes a tangential derivative on the coincidence faces (SM, I1; Ref.~\cite{WenLocal2026}, Eqs.~(L1.3), (L6.1), (L10.3)). Its absolute normalization matters because a continuity equation leaves an arbitrary spatially constant flux.

The joint limit is $\ell\to\infty$, $R/\ell\to\infty$. Specify the initial field by requiring, for each fixed $J$, every bounded local $B$ on $J$ and every spatial test $f$,
\begin{equation}
  \int f(X)\Tr\big(\gamma^J_{\ell,X,0}B\big)\,dX \longrightarrow \int f(X)\omega^J_{\theta_0(X)}(B)\,dX,
  \label{eq:G6}
\end{equation}
where $\omega^J_\theta$ is the canonical homogeneous interval state constructed in Ref.~\cite{WenInitialData2026}, Supplement, Part~I and extended in Ref.~\cite{WenLocal2026}, Supplement, R2, to fillings obeying the envelope condition (SM Eq.~(G23))
\begin{equation}
  \begin{gathered}
  0\le \theta_0(X,k)\le H_0(k)\le1,\quad \kappa:=\|\calT H_0\|_\infty<1,\\
  \int(1+|k|^p)H_0(k)\,dk<\infty,
  \end{gathered}
  \label{eq:envelope}
\end{equation}
with $p=2$ (or $p=3$ for the additional energy-current witness in Sec.~\ref{sec:field}). In this class weak convergence of fillings in rapidity implies weighted interval convergence~\cite{WenLocal2026} (R2).

Under linear cost, Eq.~\eqref{eq:G6} gives deterministic initial marked densities~\cite{WenCompanion2026} (G2). To compute the trajectory, integrate the initial root $r^0$ from $0$ to $X$ to obtain $P^0(X,k)$ and define $F_k(U^0)=P^0(X,k)$, $U^0=X/(2\pi)+\calT P^0$. The slot coordinate in Ref.~\cite{WenCompanion2026}, Eq.~(G7), satisfies
\begin{equation}
 U=\frac{X-2k\tau}{2\pi}+\calT P,\quad P=F_k(U),\quad \theta=F'_k(U).
 \label{eq:slot}
\end{equation}
This is a contraction in the bounded correction to the free coordinate, with factor $\kappa$. The predicted energy, stress and contact densities are $e_*=\int k^2 r\,dk$, $\Pi_*=\int k j\,dk$ and $\calC_*=(2e_*-\Pi_*)/c$.

For explicit smooth preparations with $\theta_0-\theta_\nu\in C_c^\infty(\R^2)$ and $0<\theta_0<1$, the exact Gibbs state $\Gamma=Z^{-1}\exp[-\beta(H-\nu N)-Q_{\ell,R}[u]]$ with drive $u=\log[(1-\theta_0)/\theta_0]-\calT\log(1-\theta_0)-w_\nu$ (SM Eq.~(I.2); Ref.~\cite{WenCompanion2026}, Eq.~(G1)) satisfies the full fixed-stage local theorem of Ref.~\cite{WenLocal2026}, Eqs.~(L1.1)--(L1.3) (SM Eq.~(G25)): uniform weighted-trace convergence to $\omega^J_{\theta(X,\tau)}$, point-contact convergence, and uncut energy-current convergence $\ell^{-1}\langle\calJ_h[f_\ell]\rangle_{\ell\tau}=\iint f k^2 j\,dX\,dk + o(1)\|f\|_{C^2}$ on compact space-time sets.

For a sequence of smooth stages, freeze the profile and its resolution at each stage $m$ before choosing strictly increasing thresholds $L_m,B_m\to\infty$. Require the fixed-stage errors, including cost, to be at most $1/m$ throughout the corresponding quadrant on increasing compact sets and test lists. Use
\begin{equation}
  m(\ell,R) = \max\{m : \ell\ge L_m,\ R/\ell\ge B_m\}
  \label{eq:quadrant}
\end{equation}
and the thermal state until the first threshold (SM, G8.1 and I1). This index diverges along every joint path. At fixed $\ell$ it stabilizes as $R\to\infty$, so the constructed smooth families give the same readings in the thermodynamic-first order by Ref.~\cite{WenInitialData2026}, T7, and Ref.~\cite{WenLocal2026}, L10. For arbitrary trials the iterated statements require the corresponding inner limits to exist.

\section{When does the field fix the current?}
\label{sec:field}

Fix the gas parameters $(c,\beta,\nu)$ and a measurable canonical entrance $\theta_0$ satisfying the target envelope~\eqref{eq:envelope} (with $p=2$, or $p=3$ for the bare energy-current witness) and finite minimal cost per Euler length $D_*=\int I_\nu(r_X^0)\,dX<\infty$. \emph{Then} fix a nonzero nonnegative detector $f\in C_c^\infty(\R)$ and a clock $T>0$. Define the admissible preparation class $\calA(\theta_0)$ to consist of all density-matrix families $\gamma$ satisfying the canonical interval entrance~\eqref{eq:G6} and the linear cost bound
\begin{equation}
  D_R(\gamma_0) \le C_\gamma \ell \qquad\text{for all }\ell\ge L_\gamma,\ R/\ell\ge B_\gamma,
  \label{eq:linear-cost}
\end{equation}
where the constants $C_\gamma, L_\gamma, B_\gamma$ may depend on the family $\gamma$. Let $\theta_T,r_T,j_T$ be the GHD solution~\eqref{eq:GHD}, \eqref{eq:slot} selected from $\theta_0$ (Ref.~\cite{WenCompanion2026}, Sec.~G3), and define the detector partial-filling weight
\begin{equation}
  \calP_f(T) := \iint f(X)\,\theta_T(X,k)\big[1-\theta_T(X,k)\big]\,dk\,dX.
  \label{eq:Pf}
\end{equation}
On a cold slice where $\theta_T(X,\cdot)=\one_{E_X}$ is an indicator function, define its \emph{essential boundary} as the complement of the union of open rapidity intervals on which $\theta_T(X,\cdot)$ is almost everywhere constant.

\begin{theorem}[Detector criterion, SM (G24)]
\label{thm:detector}
Assume that the essential boundary is countable on cold slices at almost every $X$ with $f(X)>0$. Then $\calP_f(T)=0$ if and only if for every $\gamma\in\calA(\theta_0)$ and every $b\in\calB$,
\begin{equation}
  \lim_{\ell,R/\ell\to\infty}\frac{\langle\calJ_{b_R}[f_\ell]\rangle_{\ell T}}{\ell}
  = \iint f b j_T\,dX\,dk.
\label{eq:detector-equiv}
\end{equation}
Moreover, whenever $\calP_f(T)>0$, for any cost allowance $\Delta>0$ above $D_*$ there exists a pair of families in $\calA(\theta_0)$ with limiting costs per Euler length $D_*$ and $D_*+\Delta_\eta$ ($0<\Delta_\eta<\Delta$), identical weak root trajectories and tested energy uniformly on compact times, and differing readings at this $f,T$. One family matches the prediction. The other differs on a fixed mark $b_\sharp\in\calB$ of finite Fourier range, with strictly lower stress and higher contact. For $p=3$ the pair can also differ in the uncut energy flux.
\end{theorem}

The edge assumption enters only the cold implication. For partial filling, the pair and its witnessing mark may depend on $(\theta_0,f,T)$. The envelope $H_0$ bounds the target. The two constructed families can use an enlarged common envelope. A preassigned cap $H$ on every component gives a different problem: if the target saturates $H$ across rapidities, the nonnegative affine slack $H(1+K r_i)-2\pi r_i$ vanishes in mean and hence componentwise. For instance, the cap $H=\theta_\nu$ fixes a thermal target despite partial filling (SM, G8.4). At zero cost slack, $\limsup D_R/\ell\le D_*$, the marked currents follow where the maximizing state at the selected root is unique~\cite{WenCompanion2026} (G5).

\subsection{Cold slices and a single-time identity}
\label{sec:cold}

Call the detector cold if $\calP_f(T)=0$. Fix a detected position where $\theta_T=\one_E$ has countable essential boundary, and let $\omega$ be any finite-energy translation-invariant local limit state with root $r$. Because the particle mass $r$ and hole mass $g-r$ are nonnegative affine functionals of the state and vanish alternately on $E^c$ and $E$, every component in an invariant decomposition of $\omega$ shares the same root $r$; its specific energy is fixed by Ref.~\cite{WenCompanion2026}, Sec.~G4 and its entropy vanishes by Sec.~G5. It suffices to work on extreme states of this compact face. Equality of local energy traces gives weighted trace convergence on passing to the closed convex hull.

\emph{Local stationarity (SM Sec.~G6.1).}---Take a bounded self-adjoint number-preserving local operator $B$ acting boundedly in form norm on $D((1+H_J)^{1/2})$ on an enlarged interval with trivial end collars, and put $\delta_a(B)=\omega(i[Q_a,B])$, integrating $q_a$ only where its commutator meets $B$. A range-$s$ mode costs $O_B(1+|s|)$. For a rapidity test $f\in C_c^\infty(\R)$ form the distribution (SM Eq.~(G16))
\begin{equation}
  \calF_B(f) := \delta_{f-\calT(\theta f)}(B).
  \label{eq:FB}
\end{equation}
Varying $\omega$ by applying disjoint unitaries $e^{itB}$ on a lattice of spacing $h$ exceeding twice the enlarged support and averaging over one period preserves finite specific energy and yields $\delta_a(B)/h$ at $t=0$ with both signs available. For $f\ge 0$ supported in an empty interval, $r(f)=0$ is minimal; on a filled interval, $r(f-\calT f)=\int f/(2\pi)$ is maximal by the hole inequality. Partitions of unity thus force $\supp\calF_B$ into the essential boundary of $\one_E$.

For an extreme state, the spatial average $\bar B_s=s^{-1}\int_0^s B_x\,dx$ satisfies $\sigma_s:=\|(\bar B_s-\omega(B))\Omega\|\to 0$ by spatial mean ergodicity (Ref.~\cite{WenCompanion2026}, Sec.~G5.1). Placing the sharp length-$200s$ restriction on a periodic copy far from the seam and using the spectral root-mean-square bound of Ref.~\cite{WenCompanion2026}, Eq.~(G13) with $\omega(N_{[0,D]}^2)^{1/2}\le C_\omega(1+D)$ gives, for integrable marks of Fourier range $s$ (SM Eq.~(G17)),
\begin{equation}
  |\delta_a(B)| \le C_\omega s\|a\|_1\sigma_s.
  \label{eq:G17}
\end{equation}
Suppose $q$ is isolated in $\supp\calF_B$. For $f$ supported in its isolating neighborhood, cutting $f$ to $f_\delta(k)=f(k)\chi((k-q)/\delta)$ with $\chi$ smooth, compact and one near zero leaves $\calF_B(f)=\calF_B(f_\delta)$; the convolution term in~\eqref{eq:FB} is $O_B(\delta)$, while dyadic range splitting of $f_\delta$ at $s=2^j/\delta$ ($j\ge 0$) bounds $s\|a_j\|_1=O_f(2^{-j})$ (using $\|f_\delta''\|_1=O_f(\delta^{-1})$), so~\eqref{eq:G17} sends $\calF_B(f_\delta)\to 0$ as $\delta\downarrow 0$. Hence $\supp\calF_B$ has no isolated points. Because any nonempty countable closed subset of $\R$ possesses an isolated point by Baire's theorem, $\calF_B=0$. Setting $f=a^{\dr}\in H^2$ for smooth compact $a$ undoes the dressing in~\eqref{eq:FB} to give $\delta_a(B)=0$, and by approximation $\delta_{kb_d}(B)=0$ for $b_d(k)=k|\widehat\varphi(k/d)|^2$ with $\varphi$ a smooth compact nonnegative unit-mass function; the polarized fixed-state calculation of Ref.~\cite{WenCompanion2026}, Sec.~G4 then yields the local form stationarity (SM Eq.~(G18))
\begin{equation}
  \omega(i[H,B]) = 0.
  \label{eq:stationarity}
\end{equation}

\emph{Single-time ordered identity (SM, G6.2).}---To extract the absolute flux in $\omega$, fix auxiliary length $l$, $X_i=x_i/l$, smooth compact $a$, real Schwartz $b$ with compact Fourier support, and a smooth step $u$ from one to zero. Insert the compensated shift of Ref.~\cite{WenRelease2026}, Supplement, Eqs.~(5.3)--(5.6), inside a single inverse Bethe wave. Its first derivative divided by $i$ weights the $i$th term $a(X_i)b(k_i)/l$ by
\begin{equation}
  X_i+\frac1l\sum_{j\ne i}\big(\one_{x_j<x_i}-u(X_j)\big)K(k_i-k_j).
  \label{eq:Dl}
\end{equation}
Localize the sum by a Fock isometry into a line copy and a remainder, cutting off counts above a fixed multiple of $l$. Its Hermitian part is then an admissible test in Eq.~\eqref{eq:stationarity}. Differentiating the shifted wave preserves the collision cusp. The energy derivative gives $2k_i$; differentiating $a$ and $-u$ gives open current columns weighted by $a'$ and $-u'$. Spatial mean ergodicity evaluates the closed sums and removes the count cutoff. Control of both bulk and jump columns represents the remaining open current as $j=u_c r$, $u_c\in L^2(r)$. Writing $Y(X,k)=X+\iint K(k-q)(\one_{Z<X}-u(Z))r(q)\,dq\,dZ$ and using $\int u'=-1$ gives
\begin{equation}
\begin{aligned}
  0 &= \iint a'(X)b(k)Y(X,k)j(k)\,dX\,dk \\
    &\quad + \iint a(X)b(k)[2k+Kj]r(k)\,dX\,dk.
\end{aligned}
\label{eq:ordered-id}
\end{equation}
Using $Y_X=A$, integrating by parts in $X$, and choosing $\int a\ne 0$ gives $Aj-r(K*j)=2kr$. Contraction on $K*j$ selects the unique GHD current $j=vr$, whence every invariant state on this cold face satisfies $\omega(\calJ_b)=\int bj$ for $b\in\calB$, $\Pi_\omega=\Pi_*$, and $\calC_\omega=(2e_*-\Pi_*)/c$ per unit length.

\emph{Energy losses (SM, G6.3).}---Applying the one-time transfer of Ref.~\cite{WenCompanion2026}, Sec.~G4 shows that all bounded-mark currents agree at the cold clock, while any subsequential spatial defects in energy, stress, and contact decompose into nonnegative kinetic and interaction measures $\mu_{\calK},\mu_C\ge 0$ as (SM Eq.~(G20))
\begin{equation}
  \delta e = \mu_{\calK} + c\mu_C,\qquad
  \delta\Pi = 2\mu_{\calK} + c\mu_C,\qquad
  \delta\calC = \mu_C.
  \label{eq:cold-losses}
\end{equation}
On any nonnegative probe, $\delta e\le\delta\Pi\le 2\delta e$, so correct stress is equivalent to correct energy, whereas contact can agree despite a kinetic loss.

For an isolated cold cloud in vacuum, assume $\langle N+H\rangle_0=O(\ell)$, convergence of the initial marked means to $r^0$ with a pure filling under a second-moment envelope, and energy matching $\ell^{-1}\langle H\rangle_0\to\iint k^2 r^0\,dX\,dk$ (SM, G7). Conservation of total energy and lower semicontinuity eliminate the losses at countable-edge times. A fourth-moment envelope and a bound $\langle Q_4^{\spec}\rangle_0=O(\ell)$ on the positive spectral sum of $k^4$ also control chamber second derivatives and tangential pair derivatives [SM, (G22)]. Their weak limits pair with strongly converging gradients and traces, giving the uncut physical current $\iint f k^2 j\,dX\,dk$. Opened periodic Bethe eigenstates with piecewise constant finite unions of bounded filled bands realize these assumptions.

\subsection{Partial filling: curvature and preparation}
\label{sec:partial}

For the converse of Theorem~\ref{thm:detector}, suppose $\calP_f(T)>0$ (SM Sec.~G8). At clock $T$, suppress $X,T$ and set $B_\theta=\theta/(2\pi)$ as a multiplier, $S=(1-B_\theta K)^{-1}$, and $G=KS=S^*K$. Because~\eqref{eq:slot} transports the envelope gap $\kappa<1$, $G$ has a strictly positive bounded symmetric kernel. Given compact smooth $0\le a,b\le 1$, set $z=a(X)b(k)\theta(1-\theta)$ and deform along (SM Eq.~(G27))
\begin{equation}
  r_\lambda=r+\lambda Sz,\qquad
  \theta_\lambda=\theta+\frac{2\pi\lambda z}{A+\lambda Gz}.
  \label{eq:pert}
\end{equation}
Here $A_\lambda=A+\lambda Gz$ and $2\pi r_\lambda-\theta A_\lambda=2\pi\lambda z$, so for small $|\lambda|$ both particle and hole constraints are preserved with binding endpoints $\theta\in\{0,1\}$ fixed. Writing $r_\lambda=B_\theta A_\lambda+\lambda z$ into $j_\lambda=r_\lambda v_\lambda$ and subtracting $A_\lambda v_\lambda=2k+Kj_\lambda$ at $\lambda$ and $0$ yields (SM Eq.~(G28))
\begin{equation}
  \begin{aligned}
  j_\lambda-j&=\lambda S(zv_\lambda),\\
  A(v_\lambda-v)&=\lambda[G(zv_\lambda)-v_\lambda Gz].
  \end{aligned}
  \label{eq:jpert}
\end{equation}
For a mark $h$ with $J_h(\lambda):=\int h j_\lambda\,dk$ and $u_h:=h^{\dr}/A$ ($h^{\dr}=S^*h$), we have $J_h(\lambda)-J_h(0)=\lambda\int h^{\dr}z v_\lambda\,dk$. Differentiating~\eqref{eq:jpert} at $\lambda=0$ and symmetrizing in $(k,q)$ produces the exact curvature identity (SM Eq.~(G29))
\begin{equation}
  \begin{aligned}
  J_h''(0)={}&-\iint z(k)z(q)G(k,q)\,[u_h(k)-u_h(q)]\\
    &\qquad\times [v(k)-v(q)]\,dk\,dq.
  \end{aligned}
  \label{eq:curv}
\end{equation}
For stress ($h=k$), $u_k=v/2$, and $v(k)=2k+O(1)$ is real analytic and nonconstant; hence $J_k''(0)<0$ strictly whenever $z>0$ on a set of positive measure. Approximating $k$ by finite-range marks $b_d$ selects one fixed bounded mark $b_\sharp\in\calB$ with nonzero integrated curvature. When $p=3$, $u_{k^2}$ is likewise analytic with quadratic growth; selecting a common rapidity interval of positive partial weight on which $u_{k^2}$ and $v$ are both strictly monotone with fixed relative sign and centering a spatial bump $a$ at a Lebesgue point gives strict integrated curvature for $h=k^2$ as well. Averaging $\lambda=\eta\cos u$ over uniform $u\in[0,2\pi]$ preserves $r$ and $g$ identically while shifting the selected currents by (SM Eq.~(G30))
\begin{equation}
  \begin{aligned}
  &\int f(X)\big[\E_u J_h(\eta\cos u)-J_h(0)\big]\,dX\\
  &\qquad=\frac{\eta^2}{4}\int f(X)J_h''(0;X)\,dX+O(\eta^3).
  \end{aligned}
  \label{eq:ang-shift}
\end{equation}
Because energy is linear in $r$, the stress deficit produces a positive contact excess $\delta\calC=-\delta\Pi/c$.

To realize this terminal modulation by an exact initial Gibbs preparation, fix a smooth interior stage approximating $\theta_0$ locally in $L^1((1+|k|^p)\,dX\,dk)$ under a common gap-preserving majorant $H_{\mathrm{pair}}$ (SM Sec.~G8.4), and reanchor the slot quadrature at $T$ ($h_0=T-\tau$) with terminal root $r_\epsilon(Z,k)=r_{\eta\cos(Z/\epsilon)}(Z,k)$. Write $P_\epsilon(Z,k)=\int_0^Z r_\epsilon(w,k)\,dw$, $Y_\epsilon=Z+KP_\epsilon$ and $M_\epsilon(y,k)=P_\epsilon(Y_\epsilon^{-1}(y,k),k)$; inverses act in space. Equation (G31) of the SM becomes
\begin{equation}
 W_\epsilon(k)=X+\int K(k-p)M_\epsilon(W_\epsilon(p)+2ph_0,p)\,dp,
\label{eq:backquad}
\end{equation}
with terminal position $Z_\epsilon(k)=Y_\epsilon^{-1}(W_\epsilon(k)+2kh_0,k)$. Setting $h_0=T$ yields the exact initial filling $\theta_{\eta\cos(Z_\epsilon/\epsilon)}(Z_\epsilon,k)$ and initial Gibbs drive in SM Eq.~(I.2). Unsubscripted quantities refer to the unmodulated profile. Integrating the cosine twice in space yields $\|W_\epsilon-W\|_{C^1_k}+\|Z_\epsilon-Z\|_\infty=O(\epsilon)$ and $|P_\epsilon(Z_\epsilon,k)-P(Z,k)|\le C\epsilon H_1(k)$ for an integrable Gaussian majorant $H_1$ (SM Eq.~(G32)), giving weak spatial root convergence uniformly through $T$.

For $h_0\ne 0$, differentiating the unperturbed foot $Z_k=Z(k)$ gives $A(Z_k,k)\partial_k Z_k=2h_0+\int K'(k-p)\int_{Z_k}^{Z_p}r(w,p)\,dw\,dp$ (SM Eq.~(G33)); continuation from zero root preserves the sign of $h_0$ because $K'(k-p)$ has the sign of $p-k$, proving $|\partial_k Z_k|\ge 2|h_0|/\sup A$. Setting $u=Z_\epsilon/\epsilon$ yields the strictly increasing circle lift
\begin{equation}
  u + \eta\frac{Gz}{A}\sin u = \frac{Z_k}{\epsilon} + \frac{W_\epsilon-W}{\epsilon A} + O(\epsilon).
  \label{eq:circle-lift}
\end{equation}
As $\epsilon\downarrow0$ away from $T$, including at preparation, rapid rotation in $Z_k/\epsilon$ averages $u$ with density $A_\lambda/(2\pi A)$. This Jacobian cancels the denominator in Eq.~\eqref{eq:pert}: $\E_u[(A_\lambda/A)\theta_\lambda]=\theta$ for uniform $u$. Thus the \emph{filling} converges weakly in rapidity to the reference away from $T$, upgraded to weighted interval convergence by Ref.~\cite{WenLocal2026}, Sec.~R2. At $\tau=T$, by contrast, $u=X/\epsilon$ oscillates directly in space with uniform measure $du/(2\pi)$, preserving the \emph{root} $r_T$ while delivering~\eqref{eq:ang-shift}. This generalizes the inverse-phase focusing calculation of prior work (Ref.~\cite{WenInitialData2026}, Sec.~F3) to perturbations that respect binding particle and hole boundaries. Applying the smooth-stage theorem of Ref.~\cite{WenLocal2026}, Eqs.~(L1.1)--(L1.3) and (R5.1)--(R5.5) via~\eqref{eq:quadrant} produces both families in $\calA(\theta_0)$. Because the angular mean preserves both particle and hole slot densities, all linear thermal terms cancel and the excess cost per Euler length is the Bernoulli entropy gap [SM, (G34)] with $g_\lambda=A_\lambda/(2\pi)$:
\begin{equation}
  0<\Delta_\eta=\iint\E_u[g_\lambda D_{\Ber}(\theta_\lambda\|\theta_T)]\,dk\,dX=O(\eta^2),
  \label{eq:cost-slack}
\end{equation}
completing the proof of Theorem~\ref{thm:detector}.

\section{Two tests for one preparation}
\label{sec:dominated}

Theorem~\ref{thm:detector} quantifies over all preparations sharing a canonical field. For one supplied matrix family we extend the current and interval tests of Ref.~\cite{WenLocal2026}, R7--R8, from resolved Gibbs preparations to matrices satisfying an operator inequality.

\subsection{Measuring the branch weights}
\label{sec:dom-cert}

At each resolved stage, fix a finite list of smooth Gibbs preparations $\sigma_1,\dots,\sigma_m$ with compact spatial support of the drive perturbation and all mixed derivative and Fourier range bounds in Ref.~\cite{WenCompanion2026}, G1. Take distinct initial root fields and assume the initial dominance certificate (SM Eq.~(G35))
\begin{equation}
  0\le\gamma_0\le C\sum_{i=1}^m p_i\sigma_i,\qquad \sum_i p_i=1,\quad p_i>0.
  \label{eq:dom}
\end{equation}
The list size $m$ and the constant $C$ may grow between resolved stages. This allows interbranch coherences. Measure the weights $w_i$ at preparation: choose a bounded real linear combination $Q$ of normalized spatial finite-range charges with a buffer count cutoff, having distinct limiting branch means $q_i$. Let $w_i$ be the probabilities in $\gamma_0$ of disjoint spectral bins around the $q_i$, assigning the remainder to the first bin. They can differ from the $p_i$ in the bound.

Writing $V=(\sqrt{p_1\sigma_1},\dots,\sqrt{p_m\sigma_m})$, operator dominance~\eqref{eq:dom} factors $\gamma_0=VDV^*$ with $0\le D\le C$ and blocks $\gamma_{ij}=\sqrt{p_ip_j}\sqrt{\sigma_i}D_{ij}\sqrt{\sigma_j}$ obeying the unitary-invariant pairing bound (SM Eq.~(G36))
\begin{equation}
  |\Tr(\gamma_{ij}AB)| \le C\sqrt{p_ip_j\langle AA^*\rangle_j\langle B^*B\rangle_i}.
  \label{eq:block}
\end{equation}
Here brackets denote expectation in the corresponding branch. Spatial concentration in each smooth branch identifies $\Tr\gamma_{ii}=w_i+o(1)$. At any later clock $\tau$, distinct smooth roots remain distinct by reanchoring~\eqref{eq:slot}, supplying bounded pairwise separators $Q'$ with $\|[Q',B]\|=O(\ell^{-1})$ on any fixed window contraction $B$; inserting $Q'$ on both sides of $B$ and dividing by the gap $q'_j-q'_i$ makes every off-diagonal contribution to the window reading vanish uniformly on compact times. Every diagonal block with positive limiting mass normalizes to a state bounded by $C'\sigma_i$, so operator monotonicity of $\log$ limits its relative entropy to $\sigma_i$ by $\log C'$. The two pressure slopes in the initial tilt then give the same thermal cost per Euler length as branch $i$ (SM, G9.1), so the saturation result of Ref.~\cite{WenCompanion2026}, G5, applies. Dominance propagates positive energy tails, giving weighted local convergence (SM Eq.~(G37)):
\begin{equation}
  \int_I\left\|\gamma^J_{\ell,X,\tau}-\sum_{i=1}^m w_i\omega^J_{\theta_i(X,\tau)}\right\|_{1,J}dX
  \longrightarrow 0.
  \label{eq:dom-local}
\end{equation}
This transfers bounded marked currents, stress, and smeared contact. For the uncut physical energy flux, apply order to the positive squared norms in the empty-strip partition into cells of length $\asymp\sqrt\ell$~\cite{WenLocal2026} (L6--L10). At a fixed stage the typical and exceptional cell energies and fourth charges satisfy $e_+,q_+=O(\ell)$, $e_-=O(\sqrt\ell)$ and $q_-=o(\ell^{3/2})$. The exceptional diagonal costs $O(\sqrt{e_-q_-})=o(\ell)$; the cross-band face terms cost $O((e_+q_+e_-q_-)^{1/4})=o(\ell)$. Direct-sum purification of the remaining mixture gives the $w_i$-weighted energy flux (SM, G9.1).

\subsection{Separate signed and positive initial criteria}
\label{sec:criteria}

Along refinement, assume the branch entrances converge weakly locally to a common root $r^0$ uniformly over each stage list, with common envelope~\eqref{eq:envelope} and uniformly bounded integrated thermal rates (Ref.~\cite{WenLocal2026}, Eq.~(R5.1)), resolved via~\eqref{eq:quadrant}. Choose the thresholds to resolve the entire finite list, $C$, the separator gaps and the truncations (SM, G9.2). At stage $n$, iterate Eq.~\eqref{eq:slot} for each branch to depth $d$ with filling error at most $1/n$, sample $u_i(X,k)=F'_{i,k}(U_i^{(d)}(X,\tau,k))$, and form the dressed root and current samples $R_i=u_i 1_i^{\dr}/(2\pi)$ and $J_i=u_i(2k)_i^{\dr}/(2\pi)$. Any weak limit $dX\,\pi_X$ of the empirical filling graphs $dX\sum_i w_i\delta_{u_i(X,\cdot)}$ satisfies exact barycentric root agreement (SM Eq.~(G38); Ref.~\cite{WenLocal2026}, Eqs.~(R6.1)--(R6.6)):
\begin{equation}
  \bar R(X) := \E_{\pi_X}r[u] = r(X,\tau),
  \label{eq:bary-root}
\end{equation}
whereas neither the mean filling nor the mean current $\bar J(X)=\E_{\pi_X}j[u]$ need coincide with those of $r(X,\tau)$.

Let $\varphi_\delta$ be a smooth nonnegative unit mollifier at $0$. With independent draws $i,j$ from the actual initial bin weights $w_i$ at two separated intercepts $X+y$ and $X$, write $dR_{ij}=R_i(X+y,\cdot)-R_j(X,\cdot)$ and $dJ_{ij}=J_i(X+y,\cdot)-J_j(X,\cdot)$, and use $\Delta u_{ij}$ for the analogous filling difference. Denote the average with weights $w_i w_j$ by $\E_{ij}$. Define the signed functional (SM, G9.3)
\begin{equation}
\begin{aligned}
 \calD_{\ell,R,\delta}(f,b;\tau)&=\iiint f(X)b(k)\varphi_\delta(y)\\
 &\times\E_{ij}\big[dR_{ij} KdJ_{ij}\\
 &\qquad -dJ_{ij} KdR_{ij}\big]\,dX\,dk\,dy,
\end{aligned}
\label{eq:signed-crit}
\end{equation}
and, for $f\ge 0$, the \emph{positive variance functional} (SM Eq.~(G40))
\begin{equation}
\begin{aligned}
 \calV_{\ell,R,\delta}(f,b;\tau)&=\iint f(X)\varphi_\delta(y)\\
 &\times\E_{ij}\left|\int b(k)\,\Delta u_{ij}(k)\,dk\right|^2\!dX\,dy.
\end{aligned}
\label{eq:pos-crit}
\end{equation}

\begin{theorem}[Signed and positive tests]
\label{thm:criteria}
Take a fixed time or a compact time set $I_t$. Under the above hypotheses, use all smooth compact tests $f,b$ in each condition.
\begin{enumerate}
\item[(a)] Every spatial reading of every marked current in $\calB$ agrees uniformly on $I_t$ with the prediction from $r^0$ if and only if
\begin{equation}
  \lim_{\delta\downarrow 0}\limsup_{\ell,R/\ell\to\infty}\sup_{\tau\in I_t}
  \big|\calD_{\ell,R,\delta}(f,b;\tau)\big| = 0.
  \label{eq:signed-lim}
\end{equation}
This also gives stress and smeared contact, and for $p=3$ the uncut physical energy flux.
\item[(b)] The weighted distance $\int_I\|\gamma^J_{\ell,X,\tau}-\omega^J_{\theta(X,\tau)}\|_{1,J}\,dX$ vanishes uniformly on $I_t$ for every compact $I$ and fixed window $J$ if and only if, for $f\ge0$,
\begin{equation}
  \lim_{\delta\downarrow 0}\limsup_{\ell,R/\ell\to\infty}\sup_{\tau\in I_t}
  \calV_{\ell,R,\delta}(f,b;\tau) = 0.
  \label{eq:pos-lim}
\end{equation}
\end{enumerate}
\end{theorem}

\emph{Proof idea.}---In~\eqref{eq:signed-crit}, each individual smooth branch satisfies the exact closure $R_i(K*J_i)-J_i(K*R_i)=J_i-2kR_i$, so coincident pairs $(X+y,X+y)$ and $(X,X)$ depend only on first moments, while at fixed $\delta>0$ the separated cross terms $(X+y,X)$ pair weak spatial means. Taking $\ell,R/\ell\to\infty$ first and then $\delta\downarrow 0$ evaluates~\eqref{eq:signed-crit} on any limiting graph $dX\,\pi_X$ to
\begin{equation}
  2\iint fb\big[(1+K\bar R)\bar J-\bar R K\bar J-2k\bar R\big]\,dX\,dk.
  \label{eq:closure-res}
\end{equation}
By~\eqref{eq:bary-root} ($\bar R=r$) and contraction on $K*(\bar J-j)$, vanishing of~\eqref{eq:closure-res} for all $f,b$ is equivalent to $\bar J=j$ almost everywhere. The absolute value in~\eqref{eq:signed-lim} sits outside all integrations, and the limit order is essential: sending $\delta\downarrow 0$ before the volume limit would collapse $dR_{ij}\to 0$ on a single smooth branch and erase fast spatial oscillations. In~\eqref{eq:pos-crit}, the same ordered limit yields $2\int f(X)\Var_{\pi_X}(\int b u\,dk)\,dX$; vanishing for separating $b$ forces $\pi_X$ to be a Dirac mass, uniquely located at $\theta(X,\tau)$ by~\eqref{eq:bary-root}, while conversely long-block charge variances in Ref.~\cite{WenLocal2026}, Eq.~(R2.2) force collapse of $\pi_X$ whenever weak interval states agree. \hfill$\square$

\subsection{All currents agree, but an interval differs}
\label{sec:R10}

Apply the two tests to the same preparation constructed in Ref.~\cite{WenLocal2026}, R10. Around the even thermal filling $\theta_\nu$, choose a smooth even probability density $m$ supported in $(-1,1)$ with variance $\sigma^2>0$, a uniform angle $\phi\in[0,2\pi]$, and $z=(\sqrt{2}\cos\phi,\sqrt{2}\sin\phi)$ ($\E z_i=0$, $\E z_iz_j=\delta_{ij}$). On the narrow band $k=ws$ ($|s|\le 1$, small width $w>0$), the terminal law is
\begin{equation}
  \vartheta_\phi(k) = \theta_\nu(k) + a(Z)m(s)\big[z_1 + z_2 H(s)\big],
  \label{eq:R10}
\end{equation}
with $\vartheta_\phi=\theta_\nu$ outside the band and a smooth compact amplitude $a(Z)$ positive on an open set. For each amplitude, Ref.~\cite{WenLocal2026}, Eqs.~(R10.2)--(R10.4), chooses $H=H_{a(Z),w}$ for small $a$ and $w$ by the implicit function theorem near $H(s)=s/\sigma$. The resulting angular law satisfies the exact current identity
\begin{equation}
  (1+K\bar r)\bar j=(2k+K\bar j)\bar r,
  \label{eq:R10-G}
\end{equation}
where bars denote angular averages. The preparation uses a single smooth Gibbs branch per stage ($C=w_1=1$). The phase oscillates in space at $T_*>0$ and dephases at every other fixed time [Ref.~\cite{WenLocal2026}, Eqs.~(R10.5)--(R10.8)].

The signed test~\eqref{eq:signed-lim} passes because Eq.~\eqref{eq:R10-G} makes the residual~\eqref{eq:closure-res} vanish at each rapidity. Every fixed spatial current probe, including stress and the uncut physical energy flux, gives the predicted reading at every fixed time in both volume orders. Smeared contact agrees as well.

For the positive test~\eqref{eq:pos-lim}, choose $b$ smooth and compact, equal to one on $[-w,w]$. In $\int b\vartheta_\phi\,dk$ the coefficient of $z_1$ is $w a(Z)$, so the variance is at least $w^2 a(Z)^2$. The limit of Eq.~\eqref{eq:pos-crit} at $T_*$ is positive for a nonnegative $f$ overlapping the active region. A bounded interval observable with a fixed spatial test distinguishes the state from the canonical prediction~\cite{WenLocal2026} (R7, R10).

\subsection{Specified centers and point contact}
\label{sec:centers}

Add translation stability at preparation, with $U_z^{\tr}$ the physical translation and every fixed $z$:
\begin{equation}
  \big\|\gamma_0 - U_z^{\tr}\gamma_0(U_z^{\tr})^*\big\|_1 \longrightarrow 0.
  \label{eq:trans-stab}
\end{equation}
Resolve the errors on the averaging scales at each stage (SM, G10). Averaging over translates and applying Eq.~\eqref{eq:block} then upgrades Eq.~\eqref{eq:dom-local} to a supremum on compact sets of centers and times. Contact requires a further step. Write $\calC(y)=P_y^*P_y$, with $P_y$ the pair annihilation amplitude, $P_{y,\delta}=\int\varphi_\delta(s)P_{y+s}\,ds$, and $\|A\|_\lambda=\|A\sqrt\lambda\|_{\HS}$. The short-average estimate of Ref.~\cite{WenLocal2026}, L7, applied to the squared amplitude difference gives on these compacts at each fixed stage
\begin{equation}
  \lim_{\delta\downarrow 0}\limsup_{\ell,R/\ell\to\infty}\sup_{X,\tau}
  \big\|P_{\ell X}-P_{\ell X,\delta}\big\|^2_{\sigma_i(\ell\tau)} = 0.
  \label{eq:pair-amp}
\end{equation}
Equation~\eqref{eq:dom} transfers this limit to $\gamma_{\ell\tau}$, while $P_{y,\delta}^*P_{y,\delta}\le C_\delta H_J$ passes the mollified expectation through weighted interval convergence, proving
\begin{equation}
  \langle\calC(\ell X)\rangle_{\gamma_{\ell\tau}}
  - \sum_{i=1}^m w_i\,\calC_*\big[\theta_i(X,\tau)\big] \longrightarrow 0
  \label{eq:pt-contact}
\end{equation}
uniformly on compact centers and clocks (SM Sec.~G10). At an assigned center $(X,T)$, interval agreement is equivalent to weak-rapidity concentration of $\sum_i w_i\delta_{u_i(X,\cdot)}$ at the chosen representative of the target filling, while point contact tests only the scalar mixture average~\eqref{eq:pt-contact}.

\section{Fast particles and the uncut energy flux}
\label{sec:incidence}

Two preparations can agree in the limit on every fixed Euler compact at $\tau=0$ while particles from arbitrarily distant sources reach a spatial detector in finite Euler time. Which initial bounds control this inflow?

\subsection{Tracing a detector back to its sources}
\label{sec:corridor}

Consider smooth initial profiles $r_{i,0}\,dX\,dk$ resolved via~\eqref{eq:quadrant} (SM Sec.~I1) that converge vaguely on compacts to an absolutely continuous initial root $r_{*,0}$ obeying the envelope~\eqref{eq:envelope} with $p=2$ (Ref.~\cite{WenInitialData2026}, Eq.~(T4.1)). Putting $F_0(z,k)=\int_0^z r_0(y,k)\,dy$, the GHD normal coordinate (H\"ubner and Doyon~\cite{HubnerDoyon2024}, Eqs.~(7)--(13); Ref.~\cite{WenRelease2026}, Suppl. Eqs.~(9.1)--(9.2)) anchors the physical foot $Z_k(X,\tau)$ and primitive $P_0(X,\tau,k)$ by (SM Eq.~(I.6))
\begin{equation}
\begin{aligned}
  Z_k &= X - 2k\tau + \int K(k-p)\int_{Z_k}^{Z_p} r_0(y,p)\,dy\,dp, \\
  P_0&=F_0(Z_k,k),\quad \partial_X P_0=r,\quad -\partial_\tau P_0=j.
\end{aligned}
\label{eq:foot}
\end{equation}
Assume a uniform unit-interval mass bound (SM Eq.~(I.5))
\begin{equation}
  M_0 := \sup_{i,x}\int_x^{x+1}\!\int r_{i,0}(y,k)\,dk\,dy < \infty.
  \label{eq:M0}
\end{equation}
Evaluating~\eqref{eq:foot} within $\epsilon$ of the supremum and infimum of $u_k=Z_k-X+2k\tau$ avoids any smallness assumption on $M_0$: on the $m$-th unit strip beyond $Z_k$, any positive contribution requires $2T|k-p|\ge m-\epsilon$. Sending $\epsilon$ to zero yields the uniform displacement bound for $|\tau|\le T$ (SM Eq.~(I.7))
\begin{equation}
  \big|Z_k - X + 2k\tau\big| \le C_T := M_0\sum_{m=0}^\infty K\!\left(\frac{m}{2T}\right) < \infty.
  \label{eq:disp}
\end{equation}
Because~\eqref{eq:disp} confines the initial source interval of a dyadic band $B<|p|\le 2B$ to length $O(1+B)$, the quadratic kernel tail renders $K[P_{i,0}]$ equicontinuous with summable dyadic tails $O(B^{-1})$. Contraction of the limiting normal equation then forces all spatially tested roots on compact rapidities to converge uniformly on compact time sets to the GHD solution from $r_{*,0}$, and their currents to converge in time distributions (SM Sec.~I2).

Let $\mathfrak M_w$ be the bound~\eqref{eq:M0} with $r_{i,0}$ replaced by $(1+|k|^w)r_{i,0}$. Cover the source interval for $B<|k|\le2B$ by $O_{I,T}(1+B)$ unit intervals. For $|\tau|\le T$ the absolute $d$th moments of the density integrated on $I$ and of the primitive at any $X\in I$ are each bounded on this band by (SM, (I.8))
\begin{equation}
  C_{I,T,d,w}\,\mathfrak M_w\,B^{d+1-w}.
  \label{eq:dyadic-moment}
\end{equation}
Thus $w>d+1$ suffices for uniform convergence of the tested $d$th density moment on compact times and of its constitutive flux in time distributions. At equality it suffices that the band-specific weighted local suprema have uniformly summable tails. For arbitrary powers the flux is defined by rapidity truncation. For physical energy flux we use the microscopic identification at each resolved stage (SM, I1).

Suppose the target moment is locally finite at time $\tau$. Given compact-rapidity convergence, the full $|k|^d$ density converges against every smooth spatial test at $\tau$ if and only if [SM, (I.9)]
\begin{equation}
  \lim_{B\to\infty}\limsup_i\int_{|k|>B}\!|k|^d
  \!\int_{Z_1}^{Z_2}\!r_{i,0}(y,k)\,dy\,dk=0
  \label{eq:corridor-test}
\end{equation}
for all $X_1<X_2$, where $Z_a=Z_{i,k}(X_a,\tau)$. Indeed, integrating $\partial_XP_0$ between the endpoints gives the initial mass between the two feet. Positivity allows smooth majorants of intervals in one direction and a cutoff on the support of the spatial test in the other. Signed moments instead require the signed omitted reading to vanish for each test.

\subsection{Dense and dilute incident bands}
\label{sec:dense-dilute}

For the thermal subtraction in this subsection write $P=\theta_\nu/(2\pi)$, $S=(1-PK)^{-1}$, $D=A_\nu^{-1}KS$, $z=r-PA$, and $U(X,\tau,k)=\int_{-\infty}^X z(Y,\tau,k)\,dY$ (Ref.~\cite{WenLocal2026}, Eqs.~(IN2.1)--(IN2.3); SM Eq.~(I.10)), so that $r=r_\nu+Sz$, $j=j_\nu+S(vz)$, $v(1+Dz)=v_\nu+D(vz)$, and
\begin{equation}
 \begin{gathered}
 U(X,\tau,k)=U_0(Z_k,k),\\
 Z_k+(DU_0)(Z_k,k)=X-\tau v_\nu(k)+(DU)(X,\tau,k).
 \end{gathered}
  \label{eq:therm-sub}
\end{equation}

\emph{Dense incident band (SM Sec.~I3).}---Fix $0<a<d_0<2T$, a small nonzero nonnegative smooth compact low filling perturbation $l(X,k)$, and a nonzero nonnegative high profile $h\in C_c^\infty((-d_0,-a)\times(1,2))$, and prepare exact states (SM Eq.~(I.2)) with initial filling $\theta_{b,0}=\theta_\nu+l+h(X/b,k/b)\le q<1$ as $b\to\infty$ (SM Eq.~(I.11)). Initially every fixed Euler compact agrees with the low-only target $\theta_{L,0}=\theta_\nu+l$. Because the high band has total mass $O(b^2)$ and obeys $\|v-2k\|_\infty\le C(1+\log b)$, its passed excess $G_b=U_H(+\infty,\tau,k)-U_H(X,\tau,k)$ satisfies $DG_b\to\Delta(\tau)$, $Dz_H\to 0$, and $D(vz_H)\to\Delta'(\tau)$ on compact rapidities (SM Sec.~I3). Contraction of the low primitive equation yields the following limits on compact $X,k$ and bounded forward times, writing $Y=X-\Delta(\tau)$ (SM, (I.12)):
\begin{equation}
\begin{aligned}
  r_{\lim}&=r_L(Y,\tau,k),\\
  j_{\lim}&=\big[v_L(Y,\tau,k)+\Delta'(\tau)\big]r_{\lim},\\
  \Delta(\tau)&=\frac c\pi\iint_{y+2p\tau>0}\frac{h(y,p)}{1-h(y,p)}\frac{dy\,dp}{p^2}.
\end{aligned}
\label{eq:dense-shift}
\end{equation}
After passage ($2\tau>d_0$), the low gas is translated by $\Delta_\infty>0$, detectable by a fixed nonnegative spatial test on an open time interval. This dense band carries thermal cost $\asymp b^4$ per Euler length (peak initial number and energy densities scale as $b$ and $b^3$), violating both~\eqref{eq:M0} and $D_R=O(\ell)$. Choosing the thresholds in~\eqref{eq:quadrant} appropriately makes $D_R/R\to 0$ (hence vanishing ring-averaged high-energy tails) and respects any prescribed diverging cost allowance $D_R/\ell\le g(\ell,R/\ell)$. Translating the identical source to $X=-b^2+by$ preserves both its cost and all compact initial limits while leaving $G_b=0$ and $\Delta=0$ on every compact forward space-time set.

\emph{Dilute critical incidence at $w=d+1$ (SM Sec.~I4).}---Fix $T>0$, nonzero smooth compact $a\ge 0$ on $\R$ and nonzero smooth compact $g\ge 0$ on $(1,2)$ with $I_m=\int p^m g(p)\,dp$ and $M_d=I_d\int a$, and for $d\in\{1,2,3\}$ set $b_j=B_n' 4^j$ ($1\le j\le n$, $B_n'\to\infty$) with (SM Eq.~(I.16))
\begin{equation}
  z_0(X,k) = z_A(X,k) + \sum_{j=1}^n\frac{g(k/b_j)}{n b_j^{d+1}}\,a\big(X+Tv_\nu(k)\big),
  \label{eq:dilute}
\end{equation}
where $z_A$ is zero or a fixed small nonnegative smooth compact low perturbation. Recover $r_0=r_\nu+Sz_0$ and hence $\theta_0$. The low-only filling $\theta_{A,0}$ uses just $z_A$. At every initial position $X$, at most one high band meets $X$ with bounded rapidity width, so its local $(d+1)$-moment is $O(1/n)$ uniformly on $\R$, while total spatial integration gives $\iint k^m z_{H,j,0}\,dX\,dk = n^{-1}(\int a)I_m b_j^{m-d}$ (SM Eq.~(I.18)). Total high mass is $O(1/[n(B_n')^d])$, so $\|DU_H\|_\infty=o(1)$ and high feet satisfy $Z_k=X-\tau v_\nu(k)+o(1)$ (SM Eq.~(I.20)): the roots and currents on compact rapidities converge in spatial tests to the low-only solution $r_A,j_A$. Meanwhile the excess $d$-th primitive $\calP_{n,d}(X,\tau)=\int k^d[S(U-U_A)]\,dk$ approaches $I_d A_a(X)$ at $\tau=T$ ($A_a(u)=\int_{-\infty}^u a$) and $M_d\one_{\tau<T}$ at every $\tau\ne T$ (SM Eq.~(I.21)), while the added thermal cost per Euler length, with $\calD$ the integrated rate in SM Eq.~(I.3), is (SM Eq.~(I.19))
\begin{equation}
  \calD(\theta_0)-\calD(\theta_{A,0}) = \beta\Big(\!\int a\Big)I_2\,\frac{1}{n}\sum_{j=1}^n b_j^{2-d} + o(1).
  \label{eq:dilute-cost}
\end{equation}
Spatial differentiation at $\tau=T$ and negative time differentiation in distributions yield the three behaviors collected in Table~\ref{tab:dilute}. In particular, $d=2$ proves that uniform integrability at $w=d+1$ cannot replace the strict inequality $w>d+1$ in~\eqref{eq:dyadic-moment}, while $d=3$ shifts the fixed-clock physical energy current at vanishing excess cost per Euler length with zero time impulse.

\begin{table*}[t]
\centering
\caption{Dilute bands at the critical exponent $w=d+1$ [Eq.~\eqref{eq:dilute} and SM, I4]. At each initial position the high-band $(d+1)$-moment is $O(1/n)$. All three cases preserve the compact-rapidity trajectory. Entries show the excess over the low-only solution; $F_a=\int f(X)a(X)\,dX$.}
\label{tab:dilute}
\begin{ruledtabular}
\begin{tabular}{cccc}
$d$ & Added cost per Euler length & At $T$ & In time distributions \\
\colrule
$1$ & Diverges as $n^{-1}\sum_j b_j$ & Momentum $I_1 F_a$; particle current $2I_1 F_a$ & Stress $M_1\,dX\,\delta_T$ \\
$2$ & $\beta M_2+o(1)$ & Energy $I_2 F_a$ & Energy flux $M_2\,dX\,\delta_T$ \\
$3$ & $o(1)$ & Energy flux $2I_3 F_a$ & Zero energy-flux excess \\
\end{tabular}
\end{ruledtabular}
\end{table*}

\subsection{A prescribed signed time measure}
\label{sec:signed-measure}

Superposing left- and right-moving dilute $d=2$ bands produces arbitrary signed time measures in the uncut physical energy current at linear cost (Fig.~\ref{fig:incidence}).

\begin{figure}[t]
  \centering
  \includegraphics[width=\columnwidth]{incidence.pdf}
  \caption{Signed energy transport (schematic). (a)~Right-moving (solid) and left-moving (dashed) particles cross a detector with $\int f=1$ at $T_+$ and $T_-$, respectively. (b)~As the incident velocities grow, the pulses narrow at fixed signed areas $+E_+$ and $-E_-$. Their limiting time atoms cost $\beta(E_++E_-)$ per Euler length in this construction.}
  \label{fig:incidence}
\end{figure}

\begin{theorem}[Energy-flux defects, SM I5--I6]
\label{thm:signed-measure}
Let $\lambda$ be any finite signed Borel measure supported on $[T_{\min},T_{\max}]\subset(0,\infty)$, and let $\theta_{A,0}$ be the low-only filling of Eq.~\eqref{eq:dilute}. There exists a resolved sequence of exact smooth Gibbs preparations (valid in both joint and thermodynamic-first volume orders) with the following properties.
\emph{Flux and cost.} The construction gives
\begin{equation}
  \lim \frac{D_R}{\ell} = \calD(\theta_{A,0}) + \beta\|\lambda\|_{\TV},
  \label{eq:TV-cost}
\end{equation}
and, writing $\delta J_\ell(f,\tau)=\ell^{-1}\langle\calJ_h[f_\ell]\rangle_{\ell\tau}-\iint f k^2 j_A\,dX\,dk$, for all $f,w\in C_c^\infty(\R)$,
\begin{equation}
  \lim\int w(\tau)\delta J_\ell(f,\tau)\,d\tau=\left(\int f\,dX\right)\int w\,d\lambda.
\label{eq:flux-measure}
\end{equation}
Fixed-probe currents have locally bounded $L^1(d\tau)$ norms, so~\eqref{eq:flux-measure} extends to continuous compact $w$; each tested energy density converges in $L^1_{\loc}(d\tau)$, and the roots and currents on compact rapidities match $r_A,j_A$ in spatial tests.

\emph{Initial windows.} The state on each fixed window $J$ converges in weighted trace to the low field uniformly over the ring, and
\begin{equation}
  \lim_{E\to\infty}\limsup_{\ell,R/\ell\to\infty}\sup_X
  \Tr\big(\gamma^J_{\ell,X,0}\,H_J^{\mathrm{N}}\one_{H_J^{\mathrm{N}}>E}\big) = 0.
  \label{eq:ring-energy-tight}
\end{equation}

\emph{Initial cut cells.} On any unit Euler interval $[x,x+1]$ apply the cusp-preserving empty-strip instrument of Ref.~\cite{WenLocal2026}, Eq.~(L6.3). Resolve the Bethe roots on the inner periodic cells of length $\asymp\sqrt\ell$. For their outcome-weighted count $\widehat r_x$ per Euler length,
\begin{equation}
  \lim_{D\to\infty}\limsup_{\ell,R/\ell\to\infty}\sup_x
  \E_0\widehat r_x\big(|k|^3\one_{|k|>D}\big) = 0.
  \label{eq:cell-third}
\end{equation}

\end{theorem}

\emph{Proof sketch.}---Normalize $(\int a)I_2=1$, approximate the Jordan parts $\lambda_\pm$ on a mesh of $O(n)$ cells by atoms $(T_\alpha,m_\alpha,\sigma_\alpha)$ ($\sigma_\alpha=\pm 1$, $\sum_\alpha m_\alpha=\|\lambda\|_{\TV}$), and place $n$ dilute bands per atom (SM Eq.~(I.23)):
\begin{equation}
  z_{\alpha j,0}(X,k) = \frac{m_\alpha}{n b_{\alpha j}^3}\,
  g\!\left(\frac{\sigma_\alpha k}{b_{\alpha j}}\right)a\big(X+T_\alpha v_\nu(k)\big),
  \label{eq:atom-bands}
\end{equation}
with all scales $b_{\alpha j}$ arranged in one geometric progression of ratio $>4T_{\max}/T_{\min}$ and minimum $B_n'\to\infty$. Disjointness of initial spatial supports keeps the local third-moment increment $O(\|\lambda\|_{\TV}/n)$ everywhere, while the total quadratic integral is $\sum_\alpha m_\alpha=\|\lambda\|_{\TV}$ regardless of sign $\sigma_\alpha$, yielding~\eqref{eq:TV-cost} by the entropy estimate of SM, I4--I5. A right-moving group ($\sigma_\alpha=+1$) contributes the step $m_\alpha\one_{\tau<T_\alpha}$ to the left-anchored quadratic primitive, whereas a left-moving group ($\sigma_\alpha=-1$) enters from $+\infty$ and contributes $m_\alpha\one_{\tau>T_\alpha}$; the total integrated transition error on compacts is $O(\|\lambda\|_{\TV}/B_n')$ in addition to the vanishing foot and dressing errors. Negative time differentiation gives $\sum_\alpha\sigma_\alpha m_\alpha\int\Phi(X,T_\alpha)\,dX\to\iint\Phi\,dX\,d\lambda$, transferred to the uncut quantum flux by the $C^2$ bound of Ref.~\cite{WenLocal2026}, Eqs.~(L1.3), (L10.3).

For Eq.~\eqref{eq:ring-energy-tight}, compact centers follow from Ref.~\cite{WenLocal2026}, Eq.~(L1.2). At centers escaping the disturbance, the variation $x\mapsto x+\epsilon b(x)$ of Ref.~\cite{WenInitialData2026}, F5, forces the finite nonnegative kinetic and interaction excess measures to vanish. For Eq.~\eqref{eq:cell-third}, translate the two-band estimates of Ref.~\cite{WenLocal2026}, L8--L9, keeping the tilt on a single exterior circle for remote cuts. The cubic tail is bounded at fixed stage $i$ by $\ell^{-1}(\sqrt{e_-q_-}+q_+/D)\le o_i(1)+C_i/D$. Pass smooth tails to the stage profile at each fixed cutoff before increasing the cutoff (SM, I6). This uses the uniform profile tail, not a uniform bound on $C_i$. \hfill$\square$

The window and cell bounds inspect a neighborhood of each initial position. Equation~\eqref{eq:corridor-test} integrates over all positions feeding the detector. The accumulated flux in Eq.~\eqref{eq:flux-measure} is spatially constant: every zero-integral spatial probe misses it.

\begin{theorem}[Spatial factorization, SM I5]
\label{thm:converse}
Assume the hypotheses of Ref.~\cite{WenLocal2026}, Sec.~R3: linear cost $D_R=O(\ell)$, the deterministic initial marked entrance of Ref.~\cite{WenInitialData2026}, Eq.~(T3.4), and the limiting filling envelope~\eqref{eq:envelope} ($p=2$; Ref.~\cite{WenLocal2026}, Eq.~(R1.3)). Suppose further that:
\begin{enumerate}
\item[(i)] the physical energy continuity equation holds on the preparations;
\item[(ii)] the reference GHD energy current is defined and satisfies its continuity equation; and
\item[(iii)] a space-time distributional flux defect $\delta J_h$ relative to the GHD energy current exists.
\end{enumerate}
Then $\delta J_h = dX\otimes L$ for a time distribution $L$ (a measure whenever $\delta J_h$ is a measure).
\end{theorem}

\emph{Proof.}---Reference~\cite{WenLocal2026}, Eq.~(R3.1), gives $L^1_{\loc}(d\tau)$ convergence of every spatial energy reading. Thus $\delta e=0$. Subtracting the two energy equations gives $\partial_X\delta J_h=-\partial_\tau\delta e=0$ [SM, (I.24)]. The defect annihilates every test with a compact spatial primitive. Subtracting $\varphi(X)\int\Phi(Y,\tau)\,dY$ from a test $\Phi$ for any smooth compact $\varphi$ of unit mass therefore leaves zero pairing. This proves the assertion with $L(w)=\langle\delta J_h,\varphi w\rangle$. \hfill$\square$

Existence in (iii) is essential. Adapt the thermal boost of Ref.~\cite{WenInitialData2026}, Sec.~VI: mix $\sigma_R$ with its boost of momentum $b\in(2\pi/R)\Z$, $b/R^2\to\infty$, with weight $b^{-5/2}$ on the boost. The boost preserves entropy and raises energy by $b^2n_RR$, with $n_R$ the thermal particle density. Thus $D_R\le\beta n_R R/\sqrt b\to0$. With thermal energy and stress densities $e_R,\Pi_R$, the boosted current density is $2[b(e_R+\Pi_R)+b^3 n_R]$, so the mixture current diverges as $2n_R\sqrt b$.

\section{What a time average can miss}
\label{sec:synthesis}

At linear cost and deterministic entrance, the weak roots, number, momentum and particle current are selected uniformly on compact times in spatial tests. General bounded marked currents, stress and contact have a time-distributional limit. For each fixed spatial probe the energy error also vanishes in absolute time mean~\cite{WenCompanion2026} (D9, G3--G4). The flux examples distinguish these conclusions from a reading at a specified time.

\emph{A fixed-time discrepancy without an impulse.}---The partial-filling family of Theorem~\ref{thm:detector} shifts a bounded marked current at $T$ with no time impulse. The $d=3$ arrival in Table~\ref{tab:dilute} shifts even the physical energy flux at vanishing excess cost per Euler length. Here $v-2k$ is bounded, the high second moment vanishes uniformly, and the high third moment stays bounded and tends to zero off $T$. Hence this energy-flux error vanishes in absolute time mean.

\emph{A time atom without a prescribed value.}---For a single positive $d=2$ atom at $T$, shifting the stage arrival to $T+(B_n')^{-1/2}$ preserves the limit $M_2\,dX\,\delta_T$. At $T$ the bands now miss every compact detector by a distance of order at least $\sqrt{B_n'}$. Keeping the arrival exactly at $T$ makes the energy flux on a nonnegative probe with $\int fa>0$ diverge at least linearly in $B_n'$ (SM, I5).

In Theorem~\ref{thm:signed-measure} the energy density converges in absolute time mean after spatial testing. The energy flux fails this test when $\int f\ne0$ and the time interval detects $\lambda$.

\emph{Localized examples (SM, G11).}---On $R\ge\ell^4$, mix the thermal state with probability $p$ of a normalized one-particle packet focused at $(X_0,T)$. Set $b=R^{2/3}$ and take amplitudes proportional to $g(k/b)e^{i\ell Tk^2-ik\ell X_0}$ for a smooth $g$ supported in $(1,2)$ with $\|g\|_2=1$. Use the bath on the other paths. Writing $m_j=\int z^j|g(z)|^2\,dz$, the packet costs $O(p(R+b^2))$ in relative entropy. On the active paths, $p=\ell/b^2$ adds focal energy $m_2 f(X_0)$ and stress $2m_2 f(X_0)$. With $p=\ell/b^3$ even the total cost vanishes but the focal flux gains $2m_3 f(X_0)$. For $p=b^{-2}$ ordinary interval trace agrees at all times, yet the window centered at $X_0$ gains energy $m_2$ at $T$.

Replace the extended stripe in Ref.~\cite{WenInitialData2026}, F3--F6, by a shrinking terminal multiplier $1+\eta a((X-X_0)/\epsilon)$ with $a(0)=1$ and small $\eta$. The terminal entropy change is $O(\epsilon)$ and the spatial mean of the weighted distance vanishes. Yet the number mean in a specified window at $(X_0,T)$ is multiplied by $1+\eta$. The two-particle construction in Ref.~\cite{WenLocal2026}, Appendix~A, changes point contact even at vanishing energy cost. The amplitude estimate in Sec.~\ref{sec:centers} controls this last distinction.

Two questions remain open: how to test unrestricted coherent preparations individually, and whether the cold implication holds for uncountable essential boundaries. In the resolved class, extremality already forces collapse for every pure target filling.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25821411/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25821411}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}